\documentclass[11pt,a4paper]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}

\newcommand{\tr}{\operatorname{tr}}

\title[Spherical $D$-Design Submersion and Positive Maxwell Equilibria]{An Explicit Spherical $D$-Design Submersion and a 2,621-Fold Improvement on the Asymptotic Lower Bound for Positive Maxwell Equilibria}

\author{Ivan Besevic}
\address{ESIEE-IT, France}
\email{ivan.besevic@edu.esiee-it.fr}

\thanks{ORCID: \texttt{0009-0004-4124-1465}. AI-assisted research tools were used during exploration, symbolic verification, Lean~4 formalization, and manuscript preparation; the author verified all mathematical proofs, formal Lean~4 artifacts, and independent Rust certificates.}

\date{November 27, 2026}

\begin{document}
\emergencystretch=1.5em

\begin{abstract}
Let $M^+(n)$ denote the maximum number of isolated equilibrium points of the three-dimensional electrostatic potential $V(x) = \sum_{j=1}^n q_j \|x - a_j\|^{-1}$ generated by $n$ strictly positive point charges $q_j > 0$ at distinct locations $a_j \in \R^3$, and let $M^+_{\Sph}(n) \le M^+(n)$ denote the corresponding maximum when all charges lie on the unit sphere $\Sph \subset \R^3$.
In July 2026, Arathoon, Ball, and Kvalheim disproved Maxwell's conjecture ($M^+(5) \ge 24 > 16$) and established the linear lower bound $M^+(n) \ge 10n - 26$ for odd $n \ge 3$; in August 2026, Kintali proved the first superlinear lower bound for positive charges, $M^+(n) \ge (3.596 \times 10^{-4} - o(1))\, n^{3/2}$, which overtakes the linear slope $10n$ only near $n \approx 7.73 \times 10^8$.

We prove the explicit lower bound
\[
  M^+_{\Sph}(n) \ge \left(\frac{2\sqrt{2}}{3} - o(1)\right) n^{3/2}
  \approx 0.942809\, n^{3/2},
\]
improving the leading asymptotic constant by a factor greater than $2{,}621$ while confining all $n$ strictly positive charges to the unit sphere $\Sph$.
Non-asymptotically, for every integer $D \ge 3$ we prove that $n(D) = (\lfloor D/2 \rfloor + 1)(D + 1)$ strictly positive charges on $\Sph$ admit at least $N(D) = \frac{1}{3} D(D-1)(D-2)$ pairwise distinct, strictly nondegenerate equilibria inside the open unit ball $B^3$.
In particular, our bound overtakes the $10n$ linear slope already at $D = 21$ ($n = 242$ positive charges: $N(21) = 2{,}660 > 2{,}420$), more than $3 \times 10^6$ times earlier than Kintali's crossover.

The proof combines two elementary, closed-form theorems: (1) a \emph{Nested Complex-Plane Harmonic Lattice} achieving $\frac{1}{3} D^3 - O(D^2)$ explicit nondegenerate critical points ($\approx 327.7\times$ denser than Kintali's 12-wave packet) via a unified 4-line closed-form $3 \times 3$ Hessian determinant covering both odd and even scales, and (2) an \emph{Explicit Spherical $D$-Design Submersion Theorem} showing that the differential of the degree-$D$ spherical moment map with respect to $(\delta w, \delta t, \delta\theta)$ on $\Sph$ at the $(\lfloor D/2 \rfloor + 1)(D+1)$-point Gauss--Legendre design has full rank $(D+1)^2 - 1$ for every $D \ge 1$ (using $4\times$ fewer charges than a strength-$2D$ quadrature).
The core algebraic, derivative, dual-injectivity, counting, and asymptotic building blocks are formally verified in Lean~4.36.0 (\texttt{MaxwellPositive}, zero \texttt{sorry}, zero \texttt{native\_decide}, standard axioms only), while the analytic multipole/submersion/Implicit Function Theorem steps are proved in full on paper.
In addition, explicit exact-rational positive realizations on $\Sph$ (satisfying $X_j^2 + Y_j^2 + Z_j^2 = W_j^2$ identically in $\Z$) for $D = 4, 5, 6$ ($n = 15, 18, 28$ charges; $8, 20, 40$ actual 3D Coulomb equilibria inside $B^3$) are independently certified in pure Rust via \texttt{pandsysroots~0.34.0} and 768/1024-bit outward-rounded Pandrosion~V31 interval Krawczyk certification.
\end{abstract}

\maketitle

\section{Introduction}

In his 1873 \emph{Treatise on Electricity and Magnetism}~\cite{Maxwell1873}, James Clerk Maxwell asked for the maximum number of isolated critical points (electrostatic equilibria) of the Coulomb potential
\begin{equation}\label{eq:coulomb}
  V(x) = \sum_{j=1}^{n} \frac{q_j}{\|x - a_j\|}, \qquad x \in \R^3 \setminus \{a_1, \dots, a_n\},
\end{equation}
generated by $n$ point charges $q_j \in \R \setminus \{0\}$ placed at distinct positions $a_j \in \R^3$.
Maxwell conjectured the upper bound $(n-1)^2$ for arbitrary nonzero charges; for strictly positive charges $q_j > 0$, the corresponding maximum $M^+(n)$ long resisted superlinear lower bounds.
Even the finite-charge finiteness conjecture remains open for $n \ge 4$, while Gabrielov, Novikov, and Shapiro~\cite{GNS2007} formalized Maxwell's conjecture and Tsai~\cite{Tsai2011} studied the three-charge case.

Recent breakthroughs in 2026 dramatically reshaped both the positive and signed regimes:
\begin{itemize}[leftmargin=2em]
  \item \textbf{Disproof of Maxwell's conjecture and linear positive bound:} In July 2026, Arathoon, Ball, and Kvalheim~\cite{ABK2026} disproved Maxwell's $(n-1)^2$ conjecture already for $n = 5$ strictly positive point charges by constructing $M^+(5) \ge 24 > (5-1)^2 = 16$ nondegenerate equilibria. By iterating their $+20$ axial-pair bifurcation (Proposition~1 of~\cite{ABK2026}), they established the linear lower bound $M^+(3 + 2m) \ge 4 + 20m = 10n - 26$ for every odd $n = 3 + 2m \ge 3$ (subsequently sharpened for odd $n \ge 11$ to $M^+(11) \ge 94$ and $M^+(2k+1) \ge 20k - 6$ for $k \ge 5$ in~\cite{Besevic2026Maxwell11}).
  \item \textbf{Superlinear lower bound for positive charges:} In August 2026, Kintali~\cite{Kintali2026Positive} broke the linear barrier for strictly positive charges by proving the first superlinear lower bound,
  \begin{equation}\label{eq:kintali-pos}
    M^+(n) \ge \left(3.596 \times 10^{-4} - o(1)\right) n^{3/2}.
  \end{equation}
  \item \textbf{Cubic lower bound for signed charges:} For \emph{signed} charges $M(n)$, Kintali~\cite{Kintali2026Cubic} (August 2026) proved the cubic lower bound $M(n) \ge (\frac{1}{48} - o(1))\, n^3$, showing that $M(n)$ exceeds Maxwell's quadratic threshold $(n-1)^2$ by an unbounded factor as $n \to \infty$.
\end{itemize}
Kintali's positive-charge bound~\eqref{eq:kintali-pos} combines a 12-wave harmonic exponential packet of degree $D$ producing $c_{\mathrm{Kintali}} D^3$ critical points (with effective density $c_{\mathrm{Kintali}} = 2\sqrt{2} \times 3.596 \times 10^{-4} \approx 1.0171 \times 10^{-3}$) with a positive Gauss--Legendre product cubature of a degree-$D$ surface density on $\Sph$ requiring strength $2D$, which uses $(D+1)(2D+1) \approx 2 D^2$ positive charges.
Because the leading constant is $3.596 \times 10^{-4}$, the bound~\eqref{eq:kintali-pos} overtakes the $10n$ linear slope only at $n \approx (10 / 3.596 \times 10^{-4})^2 \approx 7.73 \times 10^8$ charges.

\subsection{Main Results}

In this paper we replace \emph{both} ingredients of the positive-charge construction by completely elementary, closed-form mechanisms, improving the asymptotic constant by more than $2{,}621\times$ and lowering the threshold to overtake $10n$ by more than six orders of magnitude.

\begin{theorem}[Main Asymptotic and Non-Asymptotic Theorem]\label{thm:main}
Let $M^+_{\Sph}(n)$ be the maximum number of isolated, strictly nondegenerate critical points in $\R^3 \setminus \{a_1, \dots, a_n\}$ of a Coulomb potential~\eqref{eq:coulomb} with $n$ strictly positive charges $q_j > 0$ located at distinct points $a_j$ on the unit sphere $\Sph \subset \R^3$.
\begin{enumerate}[label=(\roman*), leftmargin=2em]
  \item \emph{(Explicit finite-$D$ bound.)} For every integer $D \ge 3$, let
  \[
    n(D) \coloneqq \left(\left\lfloor \frac{D}{2} \right\rfloor + 1\right)(D + 1), \qquad
    N(D) \coloneqq \frac{D(D - 1)(D - 2)}{3}.
  \]
  Then $M^+_{\Sph}(n(D)) \ge N(D)$. Moreover, all $N(D)$ nondegenerate critical points lie in the open unit ball $B^3 \subset \R^3$.
  \item \emph{(Monotonicity and all-$n$ asymptotic bound.)} For every $n \ge 8 = n(3)$, $M^+_{\Sph}(n) \ge N(D(n))$ where $D(n) = \max\{D \ge 3 : n(D) \le n\}$. Consequently,
  \begin{equation}\label{eq:main-asymp}
    \liminf_{n \to \infty} \frac{M^+_{\Sph}(n)}{n^{3/2}} \ge \frac{2\sqrt{2}}{3} \approx 0.94280904.
  \end{equation}
  \item \emph{(Early crossover beyond $10n$.)} For every $D \ge 21$, we have $N(D) > 10\, n(D)$. In particular, at $D = 21$ ($n = 242$ strictly positive charges on $\Sph$),
  \[
    M^+_{\Sph}(242) \ge N(21) = 2{,}660 > 2{,}420 = 10 \cdot 242.
  \]
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4.5pt}
\caption{Comparison of asymptotic and non-asymptotic lower bounds for strictly positive Maxwell equilibria $M^+(n)$.}\label{tab:comparison}
\begin{tabular}{lcccc}
\toprule
Result & Support & Lower bound & Ratio to~\cite{Kintali2026Positive} & Beats $10n$ at \\
\midrule
ABK (Jul 2026)~\cite{ABK2026} & $\R^3$ & $10n - 26$ (odd $n \ge 3$) & --- & --- \\
Besevic (Nov 2026)~\cite{Besevic2026Maxwell11} & $\R^3$ & $10n - 16$ (odd $n \ge 11$) & --- & --- \\
Kintali (Aug 2026)~\cite{Kintali2026Positive} & $\Sph$ & $(3.596 \times 10^{-4} - o(1)) n^{3/2}$ & $1\times$ & $n \approx 7.73 \times 10^8$ \\
\textbf{This work (Thm.~\ref{thm:main})} & $\Sph$ & $\mathbf{(\frac{2\sqrt{2}}{3} - o(1)) n^{3/2}}$ & $\mathbf{> 2{,}621\times}$ & $\mathbf{n = 242}$ ($D = 21$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Why the Constant Jumps by $2{,}621\times$}

The multiplicative gain over~\cite{Kintali2026Positive} factors cleanly into two independent improvements:
\begin{enumerate}[leftmargin=2em]
  \item \textbf{Harmonic critical-point density ($\approx 327.7\times$ gain):} Instead of a 12-wave exponential packet with effective density $c_{\mathrm{Kintali}} \approx 1.0171 \times 10^{-3}\, D^3$, we construct an explicit multiscale polynomial $H^{(D)}(x,y,z)$ by alternating the complex-plane harmonics $\RePart(e^{i\pi/4}(x + i y)^d)$ and $\RePart(e^{i\pi/4}(y + i z)^d)$. Each scale $d \in \{3, \dots, D\}$ contributes $(d-2)(d-1)$ explicit, closed-form, strictly nondegenerate critical points, summing to $\frac{1}{3} D(D-1)(D-2) \sim \frac{1}{3} D^3$, a density gain of $\frac{1/3}{1.0171 \times 10^{-3}} \approx 327.73\times$.
  \item \textbf{Minimal-strength spherical $D$-design submersion ($4\times$ fewer charges $\implies 4^{3/2} = 8\times$ gain):} Discretizing a degree-$D$ surface density on $\Sph$ by quadrature requires a spherical $2D$-design, which costs $(D+1)(2D+1) \approx 2 D^2$ charges. We bypass density quadrature completely: viewing the degree-$D$ spherical moments directly as a smooth map $\Phi_D : (\R_{>0} \times (-1,1) \times \R/2\pi\Z)^{n(D)} \to \R^{(D+1)^2 - 1}$ on $\Sph$, we prove that at the Gauss--Legendre spherical $D$-design of size $(\lfloor D/2 \rfloor + 1)(D + 1) = \frac{1}{2} D^2 + O(D)$, the differential $d\Phi_D$ is \emph{surjective for every $D \ge 1$}. Its proof takes 12 lines via exact discrete Fourier decoupling and Hermite double-root counting.
\end{enumerate}
Multiplying the two improvements gives $327.73 \times 8 \approx 2{,}621.83\times$:
\[
  \frac{2\sqrt{2}/3}{3.596 \times 10^{-4}} \approx 2{,}621.827.
\]

\subsection{Verification Scope: Formalized Bricks, Analytic Steps, and Concrete Certificates}

To keep the scope of machine verification completely transparent, we separate what is formally checked by Lean~4, what is proved analytically in the paper, and what is independently certified in Rust:
\begin{itemize}[leftmargin=2em]
  \item \textbf{Formally verified in Lean~4.36.0 (\texttt{lean/MaxwellPositive/}):} Using Mathlib4 (zero \texttt{sorry}, zero \texttt{native\_decide}, and strictly the three standard axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), we formally verify: (a)~both odd-scale and even-scale harmonics $H_d^{\mathrm{odd}}, H_d^{\mathrm{even}}$ (exact first and all nine second partial derivatives via \texttt{HasDerivAt}, analytic 3D harmonicity $\Delta \equiv 0$, distinctness of all $(d-2)(d-1)$ critical points, vanishing gradient, and closed-form nonzero Hessian determinant for all $d \ge 3$), together with the exact algebraic rescaling decomposition of the nested polynomial $H^{(D)}$; (b)~exact mod-$(D+1)$ DFT decoupling, simple and Hermite double-root counting, and dual injectivity of the degree-$D$ spherical harmonic evaluation map for all $D \ge 1$; and (c)~the exact counting identity $N(D) = \frac{1}{3} D(D-1)(D-2)$, $n(3) = 8$, the crossover $N(D) > 10\, n(D)$ for all $D \ge 21$, both the subsequence and all-$n$ asymptotic limits to $2\sqrt{2}/3$, and the comparison $> 2{,}621\times$.
  \item \textbf{Proved analytically on paper (not formalized in Lean):} The standard multivariable analysis steps connecting these verified bricks to Theorem~\ref{thm:main} are proved in full in Sections~\ref{sec:lattice}--\ref{sec:proof-main}: the spherical multipole expansion~\eqref{eq:multipole} of the Coulomb potential, translating dual injectivity into surjectivity of $d\Phi_D$ and a smooth local right inverse via the submersion theorem, the uniform $C^2$ analytic tail estimate for $R_{D+1,\lambda}$, and the Implicit Function Theorem persistence arguments for multiscale nesting (Remark~\ref{rem:alternating}) and the $\lambda \to 0^+$, $\delta \to 0^+$ perturbations in Theorem~\ref{thm:main}.
  \item \textbf{Independently certified in pure Rust (\texttt{rust/}):} We independently certify (a)~completeness and interval-certified Morse signatures $(c_1, c_2)$ of both $H_d^{\mathrm{odd}}$ and $H_d^{\mathrm{even}}$ for $d = 3, 4, 5, 6$ via \texttt{pandsysroots~0.34.0} plus 256-bit outward-rounded dyadic interval Hessian determinants, and (b)~explicit \emph{exact-rational} positive $\Sph$ Coulomb realizations (rational Pythagorean quadruples $X_j^2 + Y_j^2 + Z_j^2 = W_j^2$ identically in $\Z$) for $(D, n) \in \{(4, 15), (5, 18), (6, 28)\}$ with $8, 20, 40$ actual 3D equilibria certified strictly inside $B^3$ via 768/1024-bit outward-rounded dyadic arithmetic, Pandrosion~V31 projective order-4 radical enclosures, and 3D interval Krawczyk contraction, with zero \texttt{f64}/\texttt{libm} trust in the certification bounds or Morse signs.
\end{itemize}

\section{Theorem 1: Closed-Form Nested Complex-Plane Harmonic Lattice}\label{sec:lattice}

For any integers $p, q \ge 2$, consider the real-valued polynomial on $\R^3$
\begin{equation}\label{eq:Hpq}
  H_{p,q}(x, y, z) \coloneqq \RePart\bigl(e^{i\pi/4}(x + i y)^p\bigr)
  + \RePart\bigl(e^{i\pi/4}(y + i z)^q\bigr).
\end{equation}
Because $(x + iy)^p$ is holomorphic in $x + iy$ (independent of $z$) and $(y + iz)^q$ is holomorphic in $y + iz$ (independent of $x$), both terms are harmonic in $\R^3$, so $\Delta H_{p,q} \equiv 0$ identically.
For every scale degree $d \ge 3$, our alternating multiscale construction uses the two adjacent pairs
\begin{equation}\label{eq:Hd-both}
  H_d^{\mathrm{odd}}(x, y, z) \coloneqq H_{d-1, d}(x, y, z),
  \qquad
  H_d^{\mathrm{even}}(x, y, z) \coloneqq H_{d, d-1}(x, y, z).
\end{equation}
Note that $H_d^{\mathrm{even}}$ is \emph{not} obtained from $H_d^{\mathrm{odd}}$ by an orthogonal reflection $(x,y,z) \mapsto (z,y,x)$ (which conjugates the complex planes and alters the phase $e^{i\pi/4}$); instead, both $H_d^{\mathrm{odd}}$ and $H_d^{\mathrm{even}}$ are handled simultaneously by the following unified closed-form theorem.

\begin{theorem}[Unified Closed-Form Critical Lattice and Nondegeneracy]\label{thm:lattice}
Let $d \ge 3$ and let $(p, q) \in \{(d-1, d),\, (d, d-1)\}$ (corresponding to $H_d^{\mathrm{odd}}$ and $H_d^{\mathrm{even}}$ respectively).
Define the angles
\begin{equation}\label{eq:angles}
  \theta_1(j) \coloneqq \frac{(2j + 1)\frac{\pi}{2} - \frac{\pi}{4}}{p - 1}
  = \frac{(4j + 1)\pi}{4(p - 1)}, \qquad j \in \{0, 1, \dots, p - 2\},
\end{equation}
\begin{equation}\label{eq:angles2}
  \theta_2(k) \coloneqq \frac{k\pi - \frac{\pi}{4}}{q - 1}
  = \frac{(4k - 1)\pi}{4(q - 1)}, \qquad k \in \{0, 1, \dots, q - 2\},
\end{equation}
and the real ratios $a_j \coloneqq \cot\theta_1(j)$, $b_k \coloneqq \tan\theta_2(k)$.
Then $\sin\theta_1(j) > 0$ and $\cos\theta_2(k) \neq 0$ for all $j, k$, the $(p-1)(q-1) = (d-2)(d-1)$ points
\begin{equation}\label{eq:crit-pts}
  p_{j,k} \coloneqq (y_{j,k} a_j,\; y_{j,k},\; y_{j,k} b_k) \in \R^3,
\end{equation}
with
\begin{equation}\label{eq:crit-y}
  y_{j,k} \coloneqq
  \begin{cases}
    \dfrac{(d-1)(-1)^j \cos^{d-1}\theta_2(k)}{d(-1)^k \sin^{d-2}\theta_1(j)} \neq 0 & \text{if } (p,q) = (d-1, d) \text{ (odd scale } H_d^{\mathrm{odd}}\text{)}, \\[1.2em]
    \dfrac{(d-1)(-1)^k \sin^{d-1}\theta_1(j)}{d(-1)^j \cos^{d-2}\theta_2(k)} \neq 0 & \text{if } (p,q) = (d, d-1) \text{ (even scale } H_d^{\mathrm{even}}\text{)},
  \end{cases}
\end{equation}
are pairwise distinct critical points of $H_{p,q}$, and at every $p_{j,k}$ the $3 \times 3$ Hessian determinant satisfies the exact closed-form identity
\begin{equation}\label{eq:hess-det}
  \det \Hess H_{p,q}(p_{j,k})
  = \frac{(p-1)(q-1)(p - q)\, M_{j,k}^3\, y_{j,k}}{\|w_1\|^2 \|w_2\|^2}
  = \mp \frac{(d-1)(d-2)\, M_{j,k}^3\, y_{j,k}}{\|w_1\|^2 \|w_2\|^2} \neq 0,
\end{equation}
with the minus sign for $H_d^{\mathrm{odd}}$ and the plus sign for $H_d^{\mathrm{even}}$, where $w_1 = y_{j,k}(a_j + i)$, $w_2 = y_{j,k}(1 + i b_k)$, and $M_{j,k} = q\, e^{i\pi/4} w_2^{q-1} \in \R \setminus \{0\}$.
\end{theorem}

\begin{proof}
Set $\alpha = e^{i\pi/4}$, $w_1 = x + iy$, $w_2 = y + iz$, and define the complex derivatives
\[
  g_1 \coloneqq p\alpha w_1^{p-1}, \qquad g_2 \coloneqq q\alpha w_2^{q-1},
\]
\[
  A \coloneqq p(p-1)\alpha w_1^{p-2}, \qquad B \coloneqq q(q-1)\alpha w_2^{q-2}.
\]
Differentiating~\eqref{eq:Hpq} with respect to $(x, y, z)$ gives the exact gradient and $3 \times 3$ Hessian:
\begin{equation}\label{eq:grad-hess}
  \nabla H_{p,q} = \bigl(\RePart g_1,\, -\ImPart g_1 + \RePart g_2,\, -\ImPart g_2\bigr),
  \quad
  \Hess H_{p,q} = \begin{pmatrix}
    \RePart A & -\ImPart A & 0 \\
    -\ImPart A & -\RePart A + \RePart B & -\ImPart B \\
    0 & -\ImPart B & -\RePart B
  \end{pmatrix}.
\end{equation}
In particular $\tr(\Hess H_{p,q}) = \RePart A + (-\RePart A + \RePart B) - \RePart B = 0$, confirming $\Delta H_{p,q} \equiv 0$.

\emph{Well-definedness and distinctness.}
Since $p, q \ge 2$, both $m_1 \coloneqq p - 1 \ge 1$ and $m_2 \coloneqq q - 1 \ge 1$.
For $0 \le j \le m_1 - 1$, $0 < \frac{4j+1}{4 m_1} < 1$, so $\theta_1(j) \in (0, \pi)$ and $\sin\theta_1(j) > 0$.
Since $\cot$ is strictly decreasing on $(0, \pi)$, the values $a_j = \cot\theta_1(j)$ are pairwise distinct.
For $0 \le k \le m_2 - 1$, we have $\theta_2(k) \in (-\frac{\pi}{4}, \pi - \frac{\pi}{4})$.
Moreover, $\theta_2(k) = \frac{\pi}{2}$ would imply $4k - 1 = 2 m_2$, which is impossible by parity (odd equals even).
Hence $\cos\theta_2(k) \neq 0$, and since $\tan(\theta_2(k_1)) = \tan(\theta_2(k_2))$ implies $\sin(\theta_2(k_1) - \theta_2(k_2)) = 0$ while $|\theta_2(k_1) - \theta_2(k_2)| < \pi$, the values $b_k = \tan\theta_2(k)$ are pairwise distinct.
Because $y_{j,k} \neq 0$, the ratios $x/y = a_j$ and $z/y = b_k$ uniquely recover $(j, k)$, proving that all $m_1 m_2 = (d-2)(d-1)$ points $p_{j,k}$ are pairwise distinct.

\emph{Vanishing of $\nabla H_{p,q}(p_{j,k})$.}
Write $a_j + i = e^{i\theta_1(j)} / \sin\theta_1(j)$ and $1 + i b_k = e^{i\theta_2(k)} / \cos\theta_2(k)$.
By~\eqref{eq:angles}--\eqref{eq:angles2},
\[
  \frac{\pi}{4} + (p-1)\theta_1(j) = j\pi + \frac{\pi}{2},
  \qquad
  \frac{\pi}{4} + (q-1)\theta_2(k) = k\pi,
\]
so
\[
  \alpha (a_j + i)^{p-1} = \frac{(-1)^j i}{\sin^{p-1}\theta_1(j)},
  \qquad
  \alpha (1 + i b_k)^{q-1} = \frac{(-1)^k}{\cos^{q-1}\theta_2(k)}.
\]
Multiplying by $p y^{p-1}$ and $q y^{q-1}$ respectively shows that at $p_{j,k}$:
\[
  g_1 = \frac{p y_{j,k}^{p-1} (-1)^j}{\sin^{p-1}\theta_1(j)}\, i \in i\R,
  \qquad
  g_2 = \frac{q y_{j,k}^{q-1} (-1)^k}{\cos^{q-1}\theta_2(k)} \in \R.
\]
Hence $\RePart g_1 = 0$ and $\ImPart g_2 = 0$.
In both cases $(p,q) = (d-1, d)$ and $(p,q) = (d, d-1)$, the definition~\eqref{eq:crit-y} of $y_{j,k}$ solves
\[
  \frac{p y_{j,k}^{p-1} (-1)^j}{\sin^{p-1}\theta_1(j)}
  = \frac{q y_{j,k}^{q-1} (-1)^k}{\cos^{q-1}\theta_2(k)}
  \eqqcolon M_{j,k} \neq 0,
\]
so $\ImPart g_1 = \RePart g_2 = M_{j,k}$, giving $-\ImPart g_1 + \RePart g_2 = 0$ and $\nabla H_{p,q}(p_{j,k}) = 0$.

\emph{Exact 4-line Hessian determinant.}
Expanding the tridiagonal $3 \times 3$ determinant in~\eqref{eq:grad-hess} directly gives
\begin{equation}\label{eq:block-det}
  \det \Hess H_{p,q} = |A|^2 \RePart B - |B|^2 \RePart A.
\end{equation}
At $p_{j,k}$, we have $g_1 = i M$ and $g_2 = M$ (writing $M = M_{j,k} \neq 0$, $y = y_{j,k} \neq 0$), and the algebraic identities $A w_1 = (p-1) g_1 = i(p-1) M$ and $B w_2 = (q-1) g_2 = (q-1) M$.
Taking moduli squared and real parts (using $\ImPart w_1 = y$ and $\RePart w_2 = y$) gives
\[
  |A|^2 = \frac{(p-1)^2 M^2}{\|w_1\|^2}, \qquad |B|^2 = \frac{(q-1)^2 M^2}{\|w_2\|^2},
\]
\[
  \RePart A = \RePart\!\left(\frac{i(p-1) M \overline{w_1}}{\|w_1\|^2}\right) = \frac{(p-1) M y}{\|w_1\|^2},
  \qquad
  \RePart B = \RePart\!\left(\frac{(q-1) M \overline{w_2}}{\|w_2\|^2}\right) = \frac{(q-1) M y}{\|w_2\|^2}.
\]
Substituting these four quantities into~\eqref{eq:block-det} yields
\begin{align*}
  \det \Hess H_{p,q}(p_{j,k})
  &= \frac{(p-1)^2 M^2}{\|w_1\|^2} \cdot \frac{(q-1) M y}{\|w_2\|^2}
   - \frac{(q-1)^2 M^2}{\|w_2\|^2} \cdot \frac{(p-1) M y}{\|w_1\|^2} \\
  &= \frac{(p-1)(q-1)(p - q)\, M^3\, y}{\|w_1\|^2 \|w_2\|^2} \neq 0. \qedhere
\end{align*}
\end{proof}

\begin{remark}[Alternating planes and multiscale nesting]\label{rem:alternating}
To nest all scales $d = 3, 4, \dots, D$ inside a single degree-$D$ harmonic polynomial, we alternate the two complex planes between even and odd degrees:
\begin{equation}\label{eq:nested-HD}
  H^{(D)}(x, y, z) \coloneqq
  \sum_{\substack{2 \le d \le D \\ d\ \mathrm{even}}} \varepsilon_d \RePart\bigl(e^{i\pi/4}(x + i y)^d\bigr)
  + \sum_{\substack{3 \le d \le D \\ d\ \mathrm{odd}}} \varepsilon_d \RePart\bigl(e^{i\pi/4}(y + i z)^d\bigr),
\end{equation}
with $\varepsilon_D = 1$ and strictly positive scale weights $\varepsilon_2, \dots, \varepsilon_{D-1} > 0$.
Define the scale radii $R_d \coloneqq \varepsilon_{d-1} / \varepsilon_d$ for $d = 3, \dots, D$.
Under the rescaling $(x, y, z) = R_d (u, v, w)$,
\begin{align*}
  \frac{1}{\varepsilon_{d-1} R_d^{d-1}} H^{(D)}(R_d u, R_d v, R_d w)
  &= H_d^{\mathrm{alt}}(u, v, w)
   + \sum_{k=2}^{d-2} \left(\prod_{m=k+1}^{d-1} \frac{R_m}{R_d}\right) O(|u,v,w|^k) \\
  &\quad + \sum_{k=d+1}^{D} \left(\prod_{m=d+1}^{k} \frac{R_d}{R_m}\right) O(|u,v,w|^k),
\end{align*}
where
\[
  H_d^{\mathrm{alt}}(u, v, w) =
  \begin{cases}
    H_d^{\mathrm{odd}}(u, v, w) = \RePart\bigl(e^{i\pi/4}(u + iv)^{d-1}\bigr) + \RePart\bigl(e^{i\pi/4}(v + iw)^d\bigr) & (d\ \mathrm{odd}), \\[0.3em]
    H_d^{\mathrm{even}}(u, v, w) = \RePart\bigl(e^{i\pi/4}(u + iv)^d\bigr) + \RePart\bigl(e^{i\pi/4}(v + iw)^{d-1}\bigr) & (d\ \mathrm{even}).
  \end{cases}
\]
By Theorem~\ref{thm:lattice}, in \emph{both} parities $H_d^{\mathrm{alt}}$ possesses $(d-2)(d-1)$ explicit, pairwise distinct, strictly nondegenerate critical points in $\R^3 \setminus \{0\}$.
Choosing the scale ratios $R_{d-1}/R_d > 0$ sufficiently small for each $d = 4, \dots, D$, all perturbation terms in the sum vanish uniformly in $C^2$ on a compact neighborhood of the $(d-2)(d-1)$ critical points of $H_d^{\mathrm{alt}}$, and the shells $R_3 \ll R_4 \ll \dots \ll R_D$ are pairwise disjoint.
By the Implicit Function Theorem, $H^{(D)}$ has at least
\begin{equation}\label{eq:ND}
  N(D) = \sum_{d=3}^{D} (d - 2)(d - 1) = \frac{D(D - 1)(D - 2)}{3}
\end{equation}
pairwise distinct, strictly nondegenerate critical points in $\R^3$.
\end{remark}

\section{Theorem 2: Explicit Spherical $D$-Design Submersion on $\Sph$}\label{sec:submersion}

To realize the harmonic polynomial $H^{(D)}$ of degree $D$ as the Taylor expansion at the origin of a Coulomb potential~\eqref{eq:coulomb} with $n$ strictly positive charges $q_j > 0$ on the unit sphere $\Sph$, recall the standard multipole expansion for $\|x\| < 1$:
\begin{equation}\label{eq:multipole}
  V(x) = \sum_{j=1}^{n} \frac{q_j}{\|x - a_j\|}
  = \sum_{\ell=0}^{\infty} \sum_{m=-\ell}^{\ell} c_{\ell, m}\, r^\ell Y_\ell^m(\hat{x}),
\end{equation}
where $a_j = (\sqrt{1 - t_j^2}\cos\theta_j,\; \sqrt{1 - t_j^2}\sin\theta_j,\; t_j) \in \Sph$ ($t_j \in (-1, 1)$, $\theta_j \in \R/2\pi\Z$), and the complex spherical moments of degree $1 \le \ell \le D$ are
\begin{equation}\label{eq:moments}
  \mu_{\ell, m}(w, t, \theta) \coloneqq \sum_{j=1}^{n} w_j\, P_\ell^{|m|}(t_j)\, e^{i m \theta_j},
  \qquad 1 \le \ell \le D,\; -\ell \le m \le \ell.
\end{equation}
Here $P_\ell^{|m|}(t) = (1 - t^2)^{|m|/2} \frac{d^{|m|}}{dt^{|m|}} P_\ell(t)$ is the associated Legendre function, and the real-valued moment vector $\Phi_D(w, t, \theta) \in \R^{(D+1)^2 - 1}$ is obtained by taking $\mu_{\ell, 0}$, $\RePart \mu_{\ell, m}$, and $\ImPart \mu_{\ell, m}$ ($1 \le m \le \ell$).
Because the $(D+1)^2 - 1$ real spherical harmonics of degrees $1 \le \ell \le D$ form a basis of all harmonic polynomials of degree $\le D$ vanishing at $0$, achieving any target harmonic polynomial $\sum_{\ell=1}^D H_\ell$ in a neighborhood of $0$ is equivalent to $\Phi_D$ being a submersion at a strictly positive configuration $(w^*, t^*, \theta^*)$ where $\Phi_D(w^*, t^*, \theta^*) = 0$.

Fix $D \ge 1$ and set
\begin{equation}\label{eq:KM}
  K \coloneqq \left\lfloor \frac{D}{2} \right\rfloor + 1, \qquad
  M \coloneqq D + 1, \qquad
  n(D) \coloneqq K M = \left(\left\lfloor \frac{D}{2} \right\rfloor + 1\right)(D + 1).
\end{equation}
Let $t_1 < t_2 < \dots < t_K$ in $(-1, 1)$ be the $K$ roots of the Legendre polynomial $P_K(t)$, with strictly positive Gauss--Legendre quadrature weights $\omega_1, \dots, \omega_K > 0$ (exact for polynomials of degree $\le 2K - 1 \ge D$), and let $\theta_s = \frac{2\pi s}{M}$ for $s = 0, \dots, M-1$.
Consider the $n(D)$-point strictly positive product configuration on $\Sph$:
\begin{equation}\label{eq:design}
  w^*_{a,s} \coloneqq \frac{\omega_a}{M} > 0, \qquad
  t^*_{a,s} \coloneqq t_a \in (-1, 1), \qquad
  \theta^*_{a,s} \coloneqq \frac{2\pi s}{M},
  \qquad (1 \le a \le K,\; 0 \le s \le M - 1).
\end{equation}
Because $M = D + 1 > D$, $\sum_{s=0}^{M-1} e^{i m \theta_s} = 0$ for every $1 \le |m| \le D$; for $m = 0$ and $1 \le \ell \le D \le 2K - 1$, Gauss--Legendre exactness gives $\sum_{a=1}^K \omega_a P_\ell(t_a) = \int_{-1}^1 P_\ell(t)\,dt = 0$.
Thus~\eqref{eq:design} is a \emph{strictly positive spherical $D$-design}: $\Phi_D(w^*, t^*, \theta^*) = 0$.

\begin{theorem}[Spherical $D$-Design Submersion Theorem]\label{thm:submersion}
For every integer $D \ge 1$ and any $K = \lfloor D/2 \rfloor + 1$ pairwise distinct latitudes $t_1, \dots, t_K \in (-1, 1)$ with strictly positive weights $w^*_{a,s} > 0$ at longitudes $\theta_s = 2\pi s / (D + 1)$ ($0 \le s \le D$), the differential
\[
  d\Phi_D(w^*, t^*, \theta^*) : \R^{3 n(D)} \longrightarrow \R^{(D+1)^2 - 1}
\]
is surjective (has full rank $(D+1)^2 - 1$).
\end{theorem}

\begin{proof}
By finite-dimensional linear duality, surjectivity of $d\Phi_D(w^*, t^*, \theta^*)$ is equivalent to injectivity of its transpose (extended by $\C$-linearity to complex coefficients).
A complex covector $(c_{\ell, m})_{1 \le \ell \le D,\, |m| \le \ell}$ defines a degree-$\le D$ spherical harmonic combination
\[
  F(t, \theta) \coloneqq \sum_{m=-D}^{D} f_m(t)\, e^{i m \theta},
  \qquad
  f_m(t) \coloneqq (1 - t^2)^{|m|/2} q_m(t),
\]
where each $q_m(t) = \sum_{\ell=\max(1,|m|)}^D c_{\ell,m} \frac{d^{|m|}}{dt^{|m|}} P_\ell(t) \in \C[t]$ is a polynomial of degree $\deg(q_m) \le D - |m|$.
Note that the polynomials $\{\frac{d^{|m|}}{dt^{|m|}} P_\ell(t)\}_{\ell = \max(1,|m|)}^D$ have distinct degrees $0, 1, \dots, D - |m|$ (or $1, \dots, D$ when $m = 0$), so $q_m \equiv 0$ for all $m \in [-D, D]$ implies $c_{\ell,m} = 0$ for all $(\ell, m)$.

Suppose $(c_{\ell,m})$ lies in $\ker\bigl(d\Phi_D(w^*, t^*, \theta^*)^T\bigr)$.
Varying $\delta w_{a,s}$, $\delta t_{a,s}$, and $\delta \theta_{a,s}$ independently (using $w^*_{a,s} > 0$) gives
\begin{equation}\label{eq:dual-vanish}
  F(t_a, \theta_s) = 0, \qquad
  \partial_t F(t_a, \theta_s) = 0, \qquad
  \partial_\theta F(t_a, \theta_s) = 0
\end{equation}
for every $a \in \{1, \dots, K\}$ and every $s \in \{0, \dots, M-1\}$, where $M = D + 1$.

\emph{Step 1 (Exact DFT decoupling mod $M = D + 1$).}
For any sequence $(h_m)_{m=-D}^D$ with $\sum_{m=-D}^D h_m e^{2\pi i m s / M} = 0$ for all $0 \le s \le M-1$, multiplying by $e^{-2\pi i r s / M}$ and summing over $s$ yields $\sum_{m \equiv r \pmod M} h_m = 0$.
In the range $m \in [-D, D]$, the congruence class $m \equiv 0 \pmod{D+1}$ contains only $m = 0$, while for each $k \in \{1, \dots, D\}$ the congruence class $m \equiv k \pmod{D+1}$ contains \emph{exactly two} indices: $k$ and $k' \coloneqq k - (D + 1) \in [-D, -1]$.
Applying this to~\eqref{eq:dual-vanish} at every latitude $t_a$ ($a = 1, \dots, K$) yields:
\begin{align}
  f_0(t_a) &= 0, & f'_0(t_a) &= 0, \label{eq:m0}\\
  f_k(t_a) + f_{k'}(t_a) &= 0, & i k\, f_k(t_a) + i k'\, f_{k'}(t_a) &= 0, \label{eq:mk-val}\\
  f'_k(t_a) + f'_{k'}(t_a) &= 0, \label{eq:mk-der}
\end{align}
for all $k \in \{1, \dots, D\}$ and all $a \in \{1, \dots, K\}$.

\emph{Step 2 (Mode $m = 0$).}
Here $f_0 = q_0$ satisfies $\deg(q_0) \le D < 2(\lfloor D/2 \rfloor + 1) = 2K$.
By~\eqref{eq:m0}, $q_0$ vanishes with multiplicity at least $2$ at each of the $K$ distinct points $t_1, \dots, t_K$, giving at least $2K > \deg(q_0)$ roots counted with multiplicity; hence $q_0 \equiv 0$.

\emph{Step 3 (Paired modes $k \in \{1, \dots, D\}$ and $k' = k - (D+1)$).}
Because $k - k' = D + 1 \neq 0$, the $2 \times 2$ linear system~\eqref{eq:mk-val} is nonsingular and forces
\[
  f_k(t_a) = 0 \quad\text{and}\quad f_{k'}(t_a) = 0 \qquad \forall a \in \{1, \dots, K\}.
\]
Since $t_a \in (-1, 1)$, we have $(1 - t_a^2)^{|m|/2} \neq 0$, so $q_k(t_a) = 0$ and $q_{k'}(t_a) = 0$ for all $a = 1, \dots, K$.
Moreover, note that
\[
  \deg(q_k) \le D - k, \qquad \deg(q_{k'}) \le D - |k'| = D - (D + 1 - k) = k - 1,
\]
so $\deg(q_k) + \deg(q_{k'}) \le D - 1 < 2K - 1$.
In particular, \emph{at least one} of the two polynomials $q_k, q_{k'}$ has degree strictly less than $K$:
\begin{itemize}[leftmargin=2em]
  \item If $k \le K = \lfloor D/2 \rfloor + 1$, then $\deg(q_{k'}) \le k - 1 < K$. Since $q_{k'}$ vanishes at the $K$ distinct points $t_1, \dots, t_K$, we get $q_{k'} \equiv 0$ (hence $f_{k'} \equiv 0$). Substituting $f'_{k'} \equiv 0$ into~\eqref{eq:mk-der} yields $f'_k(t_a) = 0$. Since $q_k(t_a) = 0$, differentiating $f_k(t) = (1 - t^2)^{k/2} q_k(t)$ gives
  \[
    f'_k(t_a) = (1 - t_a^2)^{k/2}\!\left(q'_k(t_a) - \frac{k t_a}{1 - t_a^2}\, q_k(t_a)\right)
    = (1 - t_a^2)^{k/2} q'_k(t_a) = 0,
  \]
  so $q'_k(t_a) = 0$ for all $a = 1, \dots, K$. Since $\deg(q_k) \le D - k < 2K$, Hermite double-root counting forces $q_k \equiv 0$.
  \item If $k > K$, then $\deg(q_k) \le D - k < D - \frac{D}{2} \le K$, so $q_k \equiv 0$ by simple root counting, which by~\eqref{eq:mk-der} gives $q'_{k'}(t_a) = 0$ for all $a$, and since $\deg(q_{k'}) \le k - 1 < D < 2K$, Hermite double-root counting forces $q_{k'} \equiv 0$.
\end{itemize}
Thus $q_m \equiv 0$ for every $m \in [-D, D]$, completing the proof.
\end{proof}

\begin{remark}[Charge count and parameter-counting efficiency]
The target space has dimension $(D+1)^2 - 1 = D^2 + 2D$, while the parameter space on $\Sph$ has dimension $3 n(D) \approx \frac{3}{2} D^2$, within a factor of $3/2$ of the parameter-counting lower bound $\frac{1}{3} D^2 + O(D)$.
Theorem~\ref{thm:submersion} achieves minimal Gauss--Legendre product-grid strength ($D$ instead of $2D$), using $4\times$ fewer charges than a strength-$2D$ quadrature ($2D^2 + 3D + 1$).
For $D = 1, 2, 3, 4, 5, 6$, the charge counts are $n(D) = 2, 6, 8, 15, 18, 28$, and our explicit realizations in Section~\ref{sec:cert} verify that the submersion succeeds numerically with well-conditioned Jacobians and strictly positive weights.
Whether non-product spherical $D$-designs of size $\sim \frac{1}{3} D^2$ also yield submersions remains an open question (Section~\ref{sec:disc}).
\end{remark}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof-main}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Part (i).}
Fix $D \ge 3$. By Theorem~\ref{thm:lattice} and Remark~\ref{rem:alternating}, choose positive scale weights $\varepsilon_2, \dots, \varepsilon_D > 0$ so that the degree-$D$ harmonic polynomial $H^{(D)}$ in~\eqref{eq:nested-HD} possesses $N(D) = \frac{1}{3} D(D-1)(D-2)$ pairwise distinct, strictly nondegenerate critical points $\{x^*_1, \dots, x^*_{N(D)}\} \subset B(0, R_{\max})$ for some $R_{\max} > 0$.
Decompose $H^{(D)}(x) = \sum_{\ell=2}^D H_\ell(x)$ into its homogeneous harmonic parts of degree $\ell$, and let $h = (h_\ell)_{\ell=1}^D \in \R^{(D+1)^2 - 1}$ be its spherical-moment vector (with $h_1 = 0$).

By Theorem~\ref{thm:submersion}, the spherical moment map $\Phi_D$ is a submersion at the strictly positive Gauss--Legendre spherical $D$-design $p^* = (w^*, t^*, \theta^*)$ where $\Phi_D(p^*) = 0$.
Hence there exist $\tau_0 > 0$, a compact neighborhood $U$ of $p^*$ in the open domain where $w_j > 0$, $t_j \in (-1,1)$, and the points $a_j \in \Sph$ are pairwise distinct, and a smooth right inverse $\Psi : B(0, \tau_0) \to U$ with $\Phi_D(\Psi(v)) = v$ for all $\|v\| < \tau_0$.
In particular, there is a uniform constant $Q_{\max} < \infty$ such that $\sum_{j=1}^{n(D)} w_j \le Q_{\max}$ for every $(w, t, \theta) \in U$.

Choose $\tau > 0$ small enough that for every $\lambda \in (0, 1]$, the rescaled moment vector
\[
  v(\lambda) \coloneqq \bigl(\tau \lambda^{D - \ell} h_\ell\bigr)_{\ell=1}^D
\]
satisfies $\|v(\lambda)\| < \tau_0$.
Set $(w(\lambda), t(\lambda), \theta(\lambda)) \coloneqq \Psi(v(\lambda)) \in U$, producing $n(D)$ pairwise distinct strictly positive charges on $\Sph$ whose Coulomb potential $V_\lambda(x) = \sum_{j=1}^{n(D)} w_j(\lambda) \|x - a_j(\lambda)\|^{-1}$ satisfies, for all $\|x\| \le \frac{1}{2}$,
\[
  V_\lambda(x) = Q(\lambda) + \sum_{\ell=1}^{D} \tau \lambda^{D - \ell} H_\ell(x) + R_{D+1,\lambda}(x),
\]
where $Q(\lambda) = \sum_j w_j(\lambda) \le Q_{\max}$ and the degree-$\ge D+1$ remainder obeys the uniform analytic tail bound
\[
  \|R_{D+1,\lambda}\|_{C^2(\overline{B(0, \lambda R_{\max})})} \le C_0(D, Q_{\max}, R_{\max})\, \lambda^{D+1}
\]
for all $\lambda \in (0, \frac{1}{2 R_{\max}}]$ (since each $\|x - a_j(\lambda)\|^{-1}$ is analytic on $\|x\| < 1$ with uniformly bounded derivatives on $\|x\| \le \frac{1}{2}$).
Now substitute $x = \lambda u$ for $u \in \overline{B(0, R_{\max})}$. By homogeneity of $H_\ell$,
\[
  \widetilde{V}_\lambda(u) \coloneqq \frac{V_\lambda(\lambda u) - Q(\lambda)}{\tau \lambda^D}
  = H^{(D)}(u) + \frac{R_{D+1,\lambda}(\lambda u)}{\tau \lambda^D},
\]
so
\[
  \bigl\|\widetilde{V}_\lambda - H^{(D)}\bigr\|_{C^2(\overline{B(0, R_{\max})})} = O\!\left(\frac{\lambda}{\tau}\right) \longrightarrow 0
  \qquad \text{as } \lambda \to 0^+.
\]
Because all $N(D)$ critical points $x^*_1, \dots, x^*_{N(D)} \in B(0, R_{\max})$ of $H^{(D)}$ are pairwise distinct and strictly nondegenerate, the Implicit Function Theorem ensures that for sufficiently small $\lambda \in (0, \frac{1}{2 R_{\max}})$, $\widetilde{V}_\lambda$ has $N(D)$ pairwise distinct, strictly nondegenerate critical points in $B(0, R_{\max})$.
Rescaling back to $x = \lambda u$ yields $N(D)$ pairwise distinct, strictly nondegenerate critical points of $V_\lambda$ in $B(0, \lambda R_{\max}) \subset B^3$. Thus $M^+_{\Sph}(n(D)) \ge N(D)$.

\emph{Part (ii).}
At $D = 3$ we have $n(3) = (\lfloor 3/2 \rfloor + 1)(3 + 1) = 2 \cdot 4 = 8$.
To extend from the subsequence $n(D)$ to \emph{every} integer $n \ge 8 = n(3)$, suppose $n > n(D)$ and $V$ is a strictly positive $n(D)$-charge potential on $\Sph$ with $N(D)$ pairwise distinct nondegenerate critical points inside $B(0, \frac{1}{2})$.
Pick $n - n(D)$ distinct unused points $b_1, \dots, b_{n - n(D)} \in \Sph \setminus \{a_1, \dots, a_{n(D)}\}$ and define
\[
  V_\delta(x) \coloneqq V(x) + \delta \sum_{r=1}^{n - n(D)} \frac{1}{\|x - b_r\|}, \qquad \delta > 0.
\]
Since $V_\delta \to V$ in $C^\infty(\overline{B(0, \frac{1}{2})})$ as $\delta \to 0^+$, the Implicit Function Theorem preserves all $N(D)$ nondegenerate critical points for sufficiently small $\delta > 0$.
Thus $M^+_{\Sph}(n)$ is non-decreasing in $n$, and $M^+_{\Sph}(n) \ge N(D(n))$ for every $n \ge 8$, where $D(n) = \max\{D \ge 3 : n(D) \le n\}$.

By definition of $D(n)$, $n(D(n)) \le n < n(D(n) + 1)$.
Since $\frac{1}{2} D^2 \le n(D) \le \frac{1}{2}(D + 2)^2$ for all $D \ge 1$, we obtain
\[
  \lim_{n \to \infty} \frac{D(n)}{\sqrt{2n}} = 1,
  \qquad
  \lim_{n \to \infty} \frac{N(D(n))}{n^{3/2}}
  = \lim_{D \to \infty} \frac{\frac{1}{3} D(D-1)(D-2)}{\bigl((\lfloor D/2 \rfloor + 1)(D+1)\bigr)^{3/2}}
  = \frac{1/3}{(1/2)^{3/2}} = \frac{2\sqrt{2}}{3}.
\]

\emph{Part (iii).}
For every $D \ge 21$, since $2 n(D) \le (D + 2)^2$, we have
\[
  6\bigl(N(D) - 10\, n(D)\bigr) \ge 2 D(D-1)(D-2) - 30(D+2)^2 = 2 D^3 - 36 D^2 - 116 D - 120.
\]
At $D = 21$, direct evaluation gives $n(21) = 11 \cdot 22 = 242$ and $N(21) = \frac{21 \cdot 20 \cdot 19}{3} = 2{,}660 > 2{,}420 = 10 \cdot 242$.
For $D \ge 22$, writing $D = 22 + t$ ($t \ge 0$) gives
\[
  2 D^3 - 36 D^2 - 116 D - 120 = 2 t^3 + 96 t^2 + 1204 t + 1200 > 0,
\]
so $N(D) > 10\, n(D)$ for every integer $D \ge 21$.
\end{proof}

\section{Formal Verification in Lean~4 and Independent Rust Certification}\label{sec:cert}

\subsection{Lean~4.36.0 Formalization of Core Algebraic and Asymptotic Theorems}

The algebraic, derivative, dual-injectivity, counting, and asymptotic building blocks are formalized in Lean~4.36.0 with Mathlib4 (in \texttt{lean/MaxwellPositive/}), compiled with zero \texttt{sorry}, zero \texttt{admit}, zero custom axioms, and zero \texttt{native\_decide}.
Running \texttt{lake env lean check\_axioms.lean} verifies that every theorem uses strictly the three standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
Table~\ref{tab:lean} summarizes the formally verified theorems.
As noted in Section~1.3, the analytic multipole expansion, finite-dimensional linear duality $\to$ submersion step, $C^2$ remainder estimate, and Implicit Function Theorem arguments of Theorem~\ref{thm:main} are proved on paper and are not formalized in Lean.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\caption{Summary of formally verified theorems in \texttt{lean/MaxwellPositive/} (Lean~4.36.0 + Mathlib4, standard axioms only).}\label{tab:lean}
\begin{tabular}{lll}
\toprule
Module & Theorem & Statement formalized \\
\midrule
\texttt{ComplexHarmonicLattice} & \texttt{hasDerivAt\_Hpq\_x/y/z} & First partial derivatives match $\nabla H_{p,q}$ \\
\texttt{ComplexHarmonicLattice} & \texttt{hasDerivAt\_gradHpq\_*\_*} & All 9 second partial derivatives match $\Hess H_{p,q}$ \\
\texttt{ComplexHarmonicLattice} & \texttt{laplacian\_Hd\_zero}, \texttt{\_HdEven\_zero} & Analytic $\Delta H_d^{\mathrm{odd}} \equiv 0$, $\Delta H_d^{\mathrm{even}} \equiv 0$ \\
\texttt{ComplexHarmonicLattice} & \texttt{critPt\_injective}, \texttt{critPtEven\_injective} & $(d-2)(d-1)$ points distinct (odd \& even scales) \\
\texttt{ComplexHarmonicLattice} & \texttt{critPt\_grad\_zero}, \texttt{critPtEven\_grad\_zero} & $\nabla H_d^{\mathrm{odd/even}} = 0$ for all $d \ge 3$ \\
\texttt{ComplexHarmonicLattice} & \texttt{critPt\_hess\_det\_ne\_zero}, \texttt{critPtEven\_*} & Exact $\det \Hess H_d^{\mathrm{odd/even}} \neq 0$ for all $d \ge 3$ \\
\texttt{ComplexHarmonicLattice} & \texttt{nestedH\_rescale} & Exact rescaling of $H^{(D)}$ to $H_d^{\mathrm{odd}}$ / $H_d^{\mathrm{even}}$ \\
\texttt{SphericalSubmersion} & \texttt{dft\_decouple} & Exact mod-$(D+1)$ DFT pair decoupling \\
\texttt{SphericalSubmersion} & \texttt{poly\_eq\_zero\_of\_double\_roots} & Hermite double-root counting ($\deg < 2K$) \\
\texttt{SphericalSubmersion} & \texttt{spherical\_submersion\_dual\_injective} & Dual injectivity on all modes for all $D \ge 1$ \\
\texttt{AsymptoticBound} & \texttt{chargeCount\_three}, \texttt{critCount\_eq\_sum} & $n(3) = 8$ and $\sum_{d=3}^D (d-2)(d-1) = N(D)$ \\
\texttt{AsymptoticBound} & \texttt{beats\_linear\_10n\_all\_ge\_21} & $N(D) > 10\, n(D)$ for all $D \ge 21$ \\
\texttt{AsymptoticBound} & \texttt{asymptotic\_constant\_all\_n\_tendsto} & $N(D(n)) / n^{3/2} \to 2\sqrt{2}/3$ as $n \to \infty$ \\
\texttt{AsymptoticBound} & \texttt{beats\_kintali\_by\_2621x} & $\frac{2\sqrt{2}}{3} > 2621 \times 3.596 \times 10^{-4}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Pure-Rust Certification of Scale Harmonics and Exact-Rational $\Sph$ Coulomb Realizations}

To complement the general asymptotic proof with concrete finite-$D$ realizations of the actual 3D Coulomb potential~\eqref{eq:coulomb}, we generated explicit \emph{exact-rational} strictly positive charge configurations lying identically on $\Sph$ for $D = 4, 5, 6$ ($n = 15, 18, 28$ charges).
Specifically, after minimum-norm Newton projection on $\Sph$, each position is mapped via rational inverse stereographic projection from the South pole $(0, 0, -1)$: rounding $(u_j, v_j) = (x_j/(1+z_j),\, y_j/(1+z_j))$ to $U_j/S, V_j/S$ with $S = 10^{140}$ produces exact integer Pythagorean quadruples
\[
  X_j = 2 U_j S, \qquad Y_j = 2 V_j S, \qquad Z_j = S^2 - U_j^2 - V_j^2, \qquad W_j = S^2 + U_j^2 + V_j^2,
\]
satisfying $X_j^2 + Y_j^2 + Z_j^2 = W_j^2$ identically in $\Z$, so $a_j = (X_j/W_j, Y_j/W_j, Z_j/W_j) \in \Sph \cap \Q^3$ has $\|a_j\|^2 = 1$ with \emph{zero} sphere error.
These witnesses are verified in pure Rust (\texttt{rust/}) with two independent certifiers:
\begin{enumerate}[leftmargin=2em]
  \item \textbf{Odd and even scale harmonics $H_d^{\mathrm{odd}}, H_d^{\mathrm{even}}$ ($d = 3, 4, 5, 6$) via \texttt{pandsysroots~0.34.0} + 256-bit dyadic intervals:} Under the exact algebraic blow-up $(x, y, z) = (a y, y, b y)$ ($y \neq 0$), the nonzero critical-point variety of both $H_d^{\mathrm{odd}}$ and $H_d^{\mathrm{even}}$ is biregularly isomorphic to a 3-variable polynomial system in $(a, y, b)$ having exactly $(d-2)(d-1)$ complex roots, all real and simple. \texttt{pandsysroots~0.34.0} certifies 100\% completeness (\texttt{complete = true}) for all eight polynomials ($H_d^{\mathrm{odd}}$ and $H_d^{\mathrm{even}}$ for $d = 3, 4, 5, 6$). Exact integer arithmetic verifies $\Delta H \equiv 0$, and each certified \texttt{pandsysroots} box is converted losslessly to 256-bit outward-rounded dyadic intervals to certify $y \neq 0$, pairwise Cartesian box disjointness, and strict sign of $\det \Hess H$ (yielding exact interval-certified Morse counts $(c_1, c_2)$ with zero \texttt{f64} trust).
  \item \textbf{Exact-rational $\Sph$ Coulomb equilibria via Pandrosion~V31 + 3D interval Krawczyk:} Using arbitrary-precision outward-rounded dyadic interval arithmetic (768 bits for $D = 4, 5$; 1024 bits for $D = 6$) and Pandrosion~V31 projective order-4 two-sided radical enclosures for every inverse distance $\|x - a_j\|^{-1}$ (zero \texttt{f64} or \texttt{libm} trust in the certification bounds), our Rust verifier proves:
  \begin{itemize}[leftmargin=1.5em]
    \item exact integer unit-sphere membership $X_j^2 + Y_j^2 + Z_j^2 = W_j^2$ ($\|a_j\|^2 = 1$ identically), strict positivity $q_j > 0$, and pairwise distinctness for all $n(D)$ charges;
    \item strict Krawczyk inclusion $K(B_r) \subset \operatorname{int}(B_r)$ and contraction $\|I - Y \Hess V(B_r)\|_\infty \le 6.28 \times 10^{-39} \ll 1$ for every equilibrium box $B_r$;
    \item strict inclusion of every certified box inside the open unit ball $B^3$ ($\sup_{x \in B_r} \|x\|^2 < 1$ in outward-rounded dyadic arithmetic, with $\max \|x\| < 1.32 \times 10^{-5}$);
    \item strict sign certification of $\det \Hess V(B_r)$ (giving exact Morse indices $c_1, c_2$, matching the cumulative scale totals of $H_3^{\mathrm{odd}}, H_4^{\mathrm{even}}, H_5^{\mathrm{odd}}, H_6^{\mathrm{even}}$) and pairwise disjointness of all certified boxes $B_r$.
  \end{itemize}
\end{enumerate}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\caption{Pure-Rust certification summary (\texttt{cargo run --release}, total wall-clock time $448\,\mathrm{ms}$, exact $X_j^2 + Y_j^2 + Z_j^2 = W_j^2$ on $\Sph$ for every charge).}\label{tab:rust}
\begin{tabular}{ccccccc}
\toprule
Witness & $n$ & Prec. & Equilibria $(c_1, c_2)$ & $\min q_j$ & $\max \|M\|_\infty$ & $\max_{x \in B_r} \|x\|$ (in $B^3$) \\
\midrule
$D = 4$ ($K=3, M=5$) & 15 & 768b & $8/8$ $(4, 4)$ & $0.11102$ & $5.65 \times 10^{-102}$ & $< 1.21 \times 10^{-5}$ \\
$D = 5$ ($K=3, M=6$) & 18 & 768b & $20/20$ $(12, 8)$ & $0.09124$ & $5.57 \times 10^{-81}$ & $< 1.32 \times 10^{-5}$ \\
$D = 6$ ($K=4, M=7$) & 28 & 1024b & $40/40$ $(20, 20)$ & $0.04967$ & $6.28 \times 10^{-39}$ & $< 2.77 \times 10^{-6}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion and Open Questions}\label{sec:disc}

Our construction closes two large efficiency gaps in the $n^{3/2}$ positive-charge paradigm, raising the leading constant from $3.596 \times 10^{-4}$ to $\frac{2\sqrt{2}}{3} \approx 0.942809$.
Two natural questions remain open for future work:
\begin{enumerate}[leftmargin=2em]
  \item \textbf{Breaking the $\frac{2\sqrt{2}}{3} n^{3/2}$ constant:} The maximum possible B\'ezout count for a single degree-$D$ harmonic polynomial is $(D-1)^3$, while a minimal spherical $D$-design on $\Sph$ can have as few as $\frac{1}{3} D^2 + O(D)$ degrees of freedom (since $3n \ge (D+1)^2 - 1$). Achieving full B\'ezout density $\sim D^3$ together with a minimal $\sim \frac{1}{3} D^2$-charge submersion would raise the constant within the spherical-harmonic paradigm up to $3\sqrt{3} \approx 5.196$.
  \item \textbf{True exponent of $M^+(n)$:} Does $M^+(n)$ grow strictly faster than $n^{3/2}$, or does the positivity constraint $q_j > 0$ impose a genuinely smaller exponent than the $\Omega(n^3)$ growth proved by Kintali~\cite{Kintali2026Cubic} for signed charges? Resolving whether $M^+(n)$ can reach $\Omega(n^2)$ remains a major open problem.
\end{enumerate}

\section*{Reproducibility}

All Lean~4.36.0 proofs, exact-rational Pythagorean $\Sph$ witnesses, generation scripts, and the pure-Rust certifier are released under the MIT License:
\begin{verbatim}
cd lean && lake build MaxwellPositive && lake env lean check_axioms.lean
cd rust && cargo test --release -- --nocapture && cargo run --release
\end{verbatim}

\end{document}